\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Cost{,} time and length slack for undirected spanning trees},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Cost, time and length slack for undirected spanning trees}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-19 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/undirected-length-constrained-spanning-tree-sh-cost-stretch-hardness}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/undirected-length-constrained-spanning-tree-sh-cost-stretch-hardness/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/undirected-length-constrained-spanning-tree-sh-cost-stretch-hardness/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\section{Abstract}\label{abstract}

We prove a cost, stretch and time hardness tradeoff for general undirected spanning trees conditional on the Satisfiability Hypothesis. The proof controls reverse walks in undirected gadgets and bounds the distance to histories that omit
paid choices.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

The optimization problem allows an algorithm to exceed the input length budget while approximating cost against an optimum at the original budget. The hardness region below applies even with fixed stretch constants of arbitrary size. It
extends length-exact obstructions to positive stretch in general undirected graphs.

\section{2. Setup, Definitions, and Assumptions}\label{setup-definitions-and-assumptions}

All logarithms are base two. Input graphs are connected and simple. Each edge has length one and a positive integer cost. A tree pays each edge once. The radius is the largest tree distance from the prescribed root. The input supplies an
integer bound H for which a feasible tree exists.

\section{3. Main Results}\label{main-results}

Assume the Satisfiability Hypothesis, meaning that for every constant eta \textgreater{} 0 there is no deterministic 2\textsuperscript{O(m}(1-eta))-time algorithm for 3SAT with m clauses after removing unused variables. For all fixed real
beta, gamma, tau \textgreater= 0 with beta + 2 gamma + tau \textless{} 1 there is no deterministic 2\^{}O((log n)\^{}(1+tau))-time algorithm on n-vertex simple connected undirected graphs with unit edge lengths and integer edge costs in
{[}1,n\^{}2+1{]}, a prescribed root and an integer H with a feasible spanning tree of root radius at most H, that always returns a spanning tree of cost at most 2\^{}O((log n)\^{}beta) times the minimum cost at radius H and root radius at
most O((log n)\^{}gamma) H.

Radius from a root is the largest root distance. Length is the number of edges. Cost is the sum of edge costs, paid once each. We write OPT(H) for the minimum in the statement, and use base-two logarithms. A polynomial factor in time is
harmless. We use the same bit-cost model throughout, with random access and polynomial overhead for the lengths of addresses and operands. All exponents and the constants hidden by O are independent of the instance. In particular there is
no restriction on the fixed constant in the length guarantee.

At polynomial time the theorem excludes all ratios 2\^{}\{O((log n)\^{}\{1\ensuremath{-}\ensuremath{\varepsilon}\})\} at \textbf{each fixed length stretch}, for 0 \textless{} \ensuremath{\varepsilon} \textless{} 1. It even excludes polylogarithmic cost at stretch O((log n)\^{}\{1/2\ensuremath{-}\ensuremath{\varepsilon}\}) for 0
\textless{} \ensuremath{\varepsilon} \textless{} 1/2. This answers the deterministic general-graph question described by Hershkowitz, Huang, Jain and Korimilli {[}1, \S{}\S{}1, 1.3{]} under the stated hypothesis. For a diameter budget, feed a proposed algorithm the
bound 2H. A tree of radius H has diameter at most 2H, and radius from any specified vertex is at most diameter. Thus only a constant changes. For rooted Steiner tree take all vertices as terminals. If the output is a subgraph take a
shortest-path tree in it. No randomized hardness is inferred from a deterministic hypothesis.

\section{4. Method, Construction, and Evidence}\label{method-construction-and-evidence}

\subsection{Proof strategy and parameters}\label{proof-strategy-and-parameters}

Use two known facts. First, by the near-linear size PCP theorem in the form of {[}2, Corollary 5.1{]}, for some constant rational 0 \textless{} \ensuremath{\rho} \textless{} 1, under the stated hypothesis one cannot in deterministic time
2\textsuperscript{\{O(m}\{1\ensuremath{-}\ensuremath{\eta}\})\} for any fixed \ensuremath{\eta} \textgreater{} 0 distinguish satisfiable 3CNFs with m clauses from ones for which every assignment violates at least \ensuremath{\rho}m clauses. We may decrease the gap to make it rational. To match
conventions, an algorithm taking a fixed power saving on the gap problem would also do so on 3SAT, since after deleting unused variables the number of variables is at most 3m, and the PCP blowup is polylogarithmic over linear. The version
of SH for unrestricted CNF length used in {[}2{]} also follows from the 3SAT size hypothesis here, since 3CNF encodings have length O(m log m). The second fact is a local encoding from {[}3{]}, specified below.

The directed decision count of Hajiaghayi and Yun {[}3, \S{}\S{}8--10{]} uses the small image of a false answer at a paid decision. In an undirected graph a walk can enter that decision for free from below. We retain recent choices and charge a
separate excursion to each bypass that matters. We use tests of SAT occurrences that tolerate a few erased stages, even when the set of erasures depends on the walk. Finally we use distinct histories with repeated labels, adapting the first
mismatch argument of {[}4{]}. This step is needed because a spanning tree must reach even unused decision vertices and all the copies of a terminal. Bounding root-to-outlet walks in isolation would leave shortcuts through those vertices
unaccounted for.

Write \ensuremath{\beta}, \ensuremath{\gamma}, \ensuremath{\tau} for beta, gamma, tau. Choose a rational p satisfying

\begin{verbatim}
1/(2\ensuremath{-}\ensuremath{\beta}\ensuremath{-}2\ensuremath{\gamma}) < p < 1/(1+\ensuremath{\tau}).
\end{verbatim}

Take positive rationals u, a, w such that

\begin{verbatim}
u > \ensuremath{\gamma}p,     a > 1\ensuremath{-}p+u,     w > \ensuremath{\beta}p,     a+w+u < p,     a \ensuremath{\ne} w.   (1)
\end{verbatim}

Indeed the limiting sum of the three lower bounds is 1\ensuremath{-}p+(\ensuremath{\beta}+2\ensuremath{\gamma})p \textless{} p.~We can choose u first, then a and w strictly within the available slack. Define

\begin{verbatim}
h = ceil(m^a),     s = 2h,     b = r = ceil(m^u),    W = ceil(m^w).
\end{verbatim}

There will be s decisions along a forward route in one gadget. Its memory length is b. We use r successive gadgets on each route to a leaf. W is the number of entries in a test. In particular b=o(s), h=o(m), and W/h tends to zero or
infinity at a polynomial rate. All subsequent bounds are for sufficiently large m. Smaller inputs can be handled by exhaustive search. Fixed rational powers can be rounded by integer arithmetic.

\subsection{Local choices and tests}\label{local-choices-and-tests}

Repeat literals as necessary to give each clause three occurrences (empty clauses can be rejected). Enumerate assignments to variables with more than 3m/h occurrences. There are at most h such heavy variables, hence at most 2\^{}h guesses.
Fix one guess. Use h stages partitioning the clauses into bins of size at most ceil(m/h). A choice at such a stage assigns bits to \emph{occurrences}, respecting the heavy guess and satisfying each clause of the bin. Use another h stages
partitioning the non-heavy variables. A choice at such a stage assigns one bit to each variable in its bin. Place each variable in a currently least loaded bin, measuring load in occurrences. Immediately before the last insertion into any
bin the chosen load is at most 3m/h. The insertion adds at most that much, so the final load is at most 6m/h. The same bound holds at a clause stage. Each stage has at most 2\^{}\{O(m/h)\} choices. Empty bins have one choice. If a stage has
no choice, discard the guess.

Each of the 3m indices either is a dummy (heavy variable) or gives one link, with endpoints at its clause and variable stages. Compare variable values \emph{before} applying the literal signs. A satisfying assignment gives a guess and a
sequence of choices agreeing on every link. In a NO instance every sequence for every guess has at least \ensuremath{\rho}m disagreeing links. Indeed substituting the variable-stage values leaves at least \ensuremath{\rho}m clauses unsatisfied, and in each such clause
some occurrence must have changed.

A test is an ordered W-tuple of indices, with repetitions permitted. Retain those tests with at most

\begin{verbatim}
t = ceil(8W/h)
\end{verbatim}

incidences at each stage, counting multiplicity and giving dummies no incidences. Call the retained set C. Uniform independent draws from the 3m indices conditioned on retention are uniform on C. If W/h tends to infinity, each stage has
mean at most 2W/h, so the probability of rejecting a tuple is at most s exp(\ensuremath{-}\ensuremath{\Omega}(W/h)) = o(1) by a binomial tail bound. If W/h tends to zero we can insist that there be no shared stage between different draws. After j draws at most 2j stages
have been used. The probability to conflict on the next draw is at most 4j/h. The product of 1\ensuremath{-}4j/h over 0 \ensuremath{\le} j \textless{} W is at least exp(\ensuremath{-}O(W\ensuremath{^{2}}/h)) = exp(\ensuremath{-}o(W)), using 4W/h \textless{} 1/2 eventually. Thus C is nonempty and conditioning
inflates expectations of nonnegative quantities by at most 2\^{}\{o(W)\} in both cases.

A response supplies one bit per non-dummy draw, with its two endpoints receiving the same bit. Fix a NO instance, choices at all stages and a set of at most \ensuremath{\delta}s damaged stages, where \ensuremath{\delta}=\ensuremath{\rho}/1000. Denote the number of claims disagreeing with the
local chosen bits at stage i by e\_i, and the sum of these counts over undamaged stages by e. Put

\begin{verbatim}
x = \ensuremath{\rho}/100,    \ensuremath{\lambda} = \ensuremath{\rho}/(40 ceil(log(1/x))),    c = \ensuremath{\rho}/10.
\end{verbatim}

We claim, uniformly in the fixed data, that

\begin{verbatim}
E_{test in C} #{responses with e < \ensuremath{\lambda}W} \ensuremath{\le} 2^{\ensuremath{-}cW}.                 (2)
\end{verbatim}

At most 12\ensuremath{\delta}m indices have a damaged endpoint and there are at least (\ensuremath{\rho}\ensuremath{-}12\ensuremath{\delta})m clean disagreeing links. For each test, the sum of x\^{}e over all responses factors over entries. Its factors are 1+x\ensuremath{^{2}} on clean agreeing links, 2x on clean
disagreeing links, 1 on dummies and at most 2 on links with a damaged endpoint. The independent one-entry mean is at most

\begin{verbatim}
1+x\ensuremath{^{2}}+4\ensuremath{\delta}\ensuremath{-}(\ensuremath{\rho}\ensuremath{-}12\ensuremath{\delta})(1\ensuremath{-}2x)/3 \ensuremath{\le} 1\ensuremath{-}\ensuremath{\rho}/5.
\end{verbatim}

For the last inequality divide the excess over one by \ensuremath{\rho} and use \ensuremath{\rho} \ensuremath{\le} 1. Raising to the Wth power gives at most 2\^{}\{\ensuremath{-}\ensuremath{\rho}W/5\}. Conditioning costs at most 2\^{}\{o(W)\}, and counting the desired responses costs a factor at most x\^{}\{\ensuremath{-}\ensuremath{\lambda}W\} \ensuremath{\le}
2\^{}\{\ensuremath{\rho}W/40\}. This proves (2). In particular the damaged set need not be chosen in advance of the sequence of choices. It must be fixed before the test is sampled. \#\#\# The image test

The precise external encoding fact we use is Hajiaghayi and Yun {[}3, Lemma 10.2 and Appendix A{]}. For M \ensuremath{\ge} 4 there is a common alphabet Z\ensuremath{_{0}} and a common output set X\ensuremath{_{0}} of size F\ensuremath{_{0}} \ensuremath{\ge} 2. Each M-bit table y permits F\ensuremath{_{0}} distinct letters Z\ensuremath{_{0}}(y) in
Z\ensuremath{_{0}}. For each address and proposed bit there is a public map Z\ensuremath{_{0}} \ensuremath{\to} X\ensuremath{_{0}}, independent of y. Restricted to Z\ensuremath{_{0}}(y) its image has size F\ensuremath{_{0}} if correct, F\ensuremath{_{0}}/2 otherwise. An idle map is bijective on every Z\ensuremath{_{0}}(y). The bit length of a letter is at most
2\^{}\{O(sqrt(log M log log M))\}. Enumeration and evaluation take polynomial time in M per letter. In the cited construction X\ensuremath{_{0}} is a product of an address space and one bit, so this also gives explicit enumeration of X\ensuremath{_{0}}. No other hardness
or encoding claims from {[}3{]} are needed.

Use M=3m and at each stage store the values of the incident links at their indices, padding all other positions with zero. For a choice v let its table be y(v). Form a tuple with t slots, each having

\begin{verbatim}
R = ceil(4 min(W,s/\ensuremath{\lambda}))
\end{verbatim}

independent copies of a letter. The allowed tuple set Z(v) is Z\ensuremath{_{0}}(y(v))\^{}\{tR\} in Z = Z\ensuremath{_{0}}\^{}\{tR\}, of cardinality F = F\ensuremath{_{0}}\^{}\{tR\}. The output space is X = X\ensuremath{_{0}}\^{}\{tR\}, also of size F. For a specified test and response, use the incident
claims in tuple order, one slot per claim, using the specified map on \emph{all} R copies of the slot. Use idle maps on the remaining slots. This defines a map P\_i from Z to X independently of the choice at stage i. Consequently

\begin{verbatim}
|P_i(Z(v))| = F 2^{\ensuremath{-}R e_i}.                                      (3)
\end{verbatim}

In particular a correct response at a stage gives a bijection. If e \ensuremath{\ge} \ensuremath{\lambda}W, some undamaged i has e\_i \ensuremath{\ge} max(1,\ensuremath{\lambda}W/s) and R e\_i \ensuremath{\ge} 4W. Moreover tR \ensuremath{\le} 81 W/\ensuremath{\lambda}. For W \ensuremath{\ge} h use t \ensuremath{\le} 9W/h and R \ensuremath{\le} 9h/\ensuremath{\lambda}, and for W \textless{} h use t \ensuremath{\le} 8 and R \ensuremath{\le} 4W. Thus
log \textbar Z\textbar{} and log F are at most m\^{}\{w+o(1)\}. The cap at 4W on R matters when W is much smaller than s.

\subsection{One undirected gadget}\label{one-undirected-gadget}

All edges have length one. We temporarily use rational costs including zero. Create the following vertices and edges, keeping each distinct state description once. Only forward-realizable states are needed.

\begin{itemize}
\tightlist
\item
  The initial state is the empty S\_0. A state in layer S\_i records all letters z\_1,\ldots,z\_i and the last min(i,b) choices.
\item
  From each S\_\{i\ensuremath{-}1\} state, for every choice v at stage i, put a paid edge of cost F\^{}\{1\ensuremath{-}i\} to a separate decision D\_i indexed by that full state and v. From this decision put a free edge to each S\_i state obtained by appending a
  letter z\_i in Z(v) and updating the memory. The oldest choice drops out if necessary.
\item
  Run a private free path of length b from each S\_s state to a collector indexed by the full string z. Only equal strings share a collector. From the collector a toll edge of cost F\^{}\{\ensuremath{-}s\} goes to a single outlet o\_z. No copies of the
  outlet by memory are made.
\end{itemize}

For each test and each target in X\^{}s, define a group g containing precisely the outlets o\_z for which some response maps z to that target, coordinate by coordinate via P\_i. A group is indexed by its test and target even when two
membership sets happen to coincide. There are q=\textbar C\textbar{} F\^{}s groups. The forward length to an outlet, plus one more edge for entering a child below, is L=2s+b+2.

In YES use the fixed satisfying choices at every reachable forward state, buying each such decision, its free outputs and all the resulting tails and tolls. At stage i there are F\^{}\{i\ensuremath{-}1\} reached prefixes with unique memories, giving
cost one. The F\^{}s outlet tolls cost one in total. Every group has a reached member, by the truthful response and (3). The cost is s+1. If some group is empty during construction, discard that guess. This cannot discard the satisfying
guess.

In NO fix any purchases of cost B within the gadget, granting all free edges. Let K=floor(\ensuremath{\delta} s b). A group is hit if one of its outlets can be reached from S\_0 in at most K edges. We will prove

\begin{verbatim}
fraction of groups hit \ensuremath{\le} B (2^{\ensuremath{-}cW}+2^{\ensuremath{-}3W}).                      (4)
\end{verbatim}

\textbf{Last visits.} For each outlet reachable within K fix one witnessing walk, independently of the random test used later. Stop the walk at its first arrival there. For each i, consider the last visit to the whole layer S\_\{i\ensuremath{-}1\} and
the last visit to the whole layer D\_i. The former must be followed immediately by a paid edge into D\_i. The latter must be followed immediately by a free forward crossing to S\_i. Indeed the layers up through the state layers occur in
series, with no edges skipping any. In particular, the last D\_i precedes the last S\_i. Write v\_i for the choice at the last D\_i. The final letter z\_i belongs to Z(v\_i), since after this crossing the ith letter cannot change without
returning to D\_i. The prefix on the last S\_\{i\ensuremath{-}1\} equals z\_\{\textless i\} for the same reason. The collector forgets only the memory. The v\_i need not together describe the memories seen along the walk.

Mark i damaged if no paid decision for prefix z\_\{\textless i\} and choice v\_i was purchased, allowing any earlier memory. If damaged, the first D\_i just after the last S\_\{i\ensuremath{-}1\} and the last D\_i have different choices. In the interval
between them S\_\{i\ensuremath{-}1\} is never visited. The only way to change the choice at i is to get as far as S\_\{i+b\} when i+b \ensuremath{\le} s, or as far as a collector otherwise. To verify this, assign the value at i to each intervening state using its
remembered list, and to each decision using its recorded preceding state or, for D\_i, its own choice. Even D\_\{i+b\} records the preceding choice at i. Along all edges before the stated boundary these values agree. When i+b\textgreater s,
continue the last value along each private tail up to but excluding the collector. Hence the interval must reach the boundary and has length at least b. The intervals are disjoint in edges, because the last D\_i precedes the last S\_i. At
most K/b \ensuremath{\le} \ensuremath{\delta}s indices are damaged.

\textbf{Counting targets.} Each reached outlet now has a fixed sequence of choices and damaged set to which (2) applies. For a uniform test and uniform independent target, the responses with e \textless{} \ensuremath{\lambda}W at that outlet give probability
at most 2\textsuperscript{\{\ensuremath{-}cW\}/F}s of a hit, since each response gives just one target. There are at most BF\^{}s reached outlets by the tolls. This bounds the first contribution to (4).

For the other responses there is an undamaged i with R e\_i \ensuremath{\ge} 4W. Charge the hit to a purchased decision for this prefix and v\_i, which exists by the definition of undamaged. Fix any test. For any such decision and response, the earlier
targets are fixed by the stored letter prefix, whether or not the earlier choices were damaged. The ith target has at most F 2\^{}\{\ensuremath{-}4W\} possible values by (3) whenever this charge applies. Allow all F\^{}\{s\ensuremath{-}i\} later targets. There are
at most 2\^{}W responses. Dividing by F\^{}s gives a fraction at most

\begin{verbatim}
2^W F 2^{\ensuremath{-}4W} F^{s\ensuremath{-}i}/F^s = 2^{\ensuremath{-}3W} F^{1\ensuremath{-}i}
\end{verbatim}

per decision, including every walk that might be charged to it. Summing over purchased decisions gives the second contribution to (4). There is no factor counting walks or damaged sets. \#\#\# Repeated groups and spanning trees

A history at depth j is a sequence of j pairs (z,g) such that o\_z belongs to g. Its label is the word of groups obtained by forgetting the z's. Histories with the same label remain distinct. Start with the empty history as root. At every
history of depth j\textless r attach a private copy of the gadget, identifying its start with the history. Scale all costs in the copy by q\^{}\{\ensuremath{-}j\}. From each outlet add a free edge to the fresh child history for each incident group.
Histories of depth r are single vertices. Assign every history and all vertices of its outgoing gadget to the class indexed by its label. In particular a child belongs to its own class. To each class add a hub with separate free arms of
length A=rL to every member. Set H=3A.

This is a simple undirected graph. Distinct choices use different decision vertices, and distinct letters from any one decision lead to distinct states. Tails have private interiors, and even when b=1 each start has one collector. Each
child has only one parent link. All arms have private interiors and distinct ends within their class. Every history is forward reachable in the full graph since all its outlets occur in the construction. All other vertices are connected by
the gadget edges or arms. Each history is within A forward steps of the root. All vertices and arm interiors are within H via a history of their class. Thus all non-discarded guesses, including on NO inputs, give feasible instances.

In YES select one representative history per label recursively. Start with the root. At each representative buy the satisfying solution in its gadget and use one reached member per group to select the child representatives. All
representatives are within A and every class is spanned within 2A additional steps via its hub. At depth j\textless r there are q\^{}j representatives, so the total cost is at most r(s+1). Taking a shortest-path tree preserves the radius
bound and cannot increase cost.

In NO take arbitrary purchases of total cost B' and grant all free edges. For each nonterminal label p' project the union of purchases from all its copies to one inner gadget, with original unscaled cost B\_\{p'\}. The projection may
introduce extra paths. The cost satisfies

\begin{verbatim}
sum_{j<r} q^{\ensuremath{-}j} sum_{|p'|=j} B_{p'} \ensuremath{\le} B'.                         (5)
\end{verbatim}

Fix any target word of r groups. A position is a miss if the projected gadget at the corresponding prefix does not hit the next group in the sense of (4). Set T=min(A,K). We claim \textbf{every path} from the root to a history of the target
label has length at least T times the number of misses.

Give each history matching a target prefix the base value T times the number of previous misses, including the position just completed. At such a history, if the next position is a miss, assign each vertex of its outgoing gadget the base
plus the distance from the start in the projected purchases truncated at T, using T for infinite distance. Otherwise give the whole gadget the base. For a child continuing the match, the parent outlet has exactly the child's base. On a miss
this uses that every outlet belonging to that group has projected distance greater than K. For a child first breaking the match freeze its parent outlet's value throughout the child and its entire descendant subtree, including all owned
gadgets.

All purchased non-arm edges now change value by at most one, by truncated distance in the projection or by equality. At any matching label the class range is at most T. At a mismatching label all histories have the same first mismatch
index, hence inherit values from a common interval of width T above the same base. Give the hub the minimum of its class and interpolate along each arm. The arm length A is at least T. Every purchased edge changes value by at most one,
which proves the path claim by telescoping. In particular undirected returns, mixed use of several copies, and visits to unused terminals cannot evade the bound.

If the returned radius is at most rT/4 then each target word has at least 3r/4 hits. Every word has a history since all groups are nonempty. For a uniform word its next letter at each prefix is uniform. By (4) and (5) the expected number of
hits is at most

\begin{verbatim}
(2^{\ensuremath{-}cW} + 2^{\ensuremath{-}3W}) sum_{j<r} q^{\ensuremath{-}j} sum_{|p'|=j} B_{p'}
\ensuremath{\le} (2^{\ensuremath{-}cW} + 2^{\ensuremath{-}3W}) B'.
\end{verbatim}

This is o(1) when

\begin{verbatim}
B' \ensuremath{\le} r(s+1) 2^{floor(cW/2)},                                        (6)
\end{verbatim}

contradicting 3r/4. This establishes the soundness gap.

\subsection{Size, costs and time}\label{size-costs-and-time}

One gadget has log size O(bm/h + s log \textbar Z\textbar{} + log m), counting both vertices and edges. Indeed each state uses at most s letters and b choices and a decision adds at most one more choice. Enumerate by forward extensions,
merging identical state descriptions after each layer, retaining all incident edges. Each history has at most q \textbar Z\textbar\^{}s children. \textbf{The memory factor does not enter this branching bound}, because all last states with
the same z share one outlet. Moreover log q \ensuremath{\le} W log(3m) + s log F. Filtering all candidate tuples, enumerating targets and responses and evaluating the maps is sufficient to build the incidence table. The polynomial per-letter time from
{[}3{]} and the lengths of the arms add at most polynomial factors in m per relevant object. Even taking polynomial overhead in the total enumeration, the logarithm of construction time and log n are at most

\begin{verbatim}
O(bm/h + r(s log |Z| + log q) + log m)
   = O(m^{1+u\ensuremath{-}a} + m^{a+w+u+o(1)}) = O(m^p)                       (7)
\end{verbatim}

by (1). The extra 2\^{}W responses per test are absorbed in this estimate.

Let J=q\^{}\{r\ensuremath{-}1\} F\^{}s. Multiplication by J clears all denominators and J \ensuremath{\le} q\^{}r \ensuremath{\le} n since there is a distinct leaf history for every group word. A rational edge cost d in {[}0,1{]} becomes the positive integer

\begin{verbatim}
d' = n J d + 1 \ensuremath{\le} n\ensuremath{^{2}}+1.
\end{verbatim}

A tree always pays exactly n\ensuremath{-}1 extra. Its original cost can be recovered exactly. This change has no effect on paths or on (7).

Suppose the claimed algorithm exists. Run it on each non-discarded guess and verify the returned tree, accepting if its radius is at most rT/4 and its original cost satisfies (6). NO cannot pass. On the satisfying guess, OPT in the new
units is at most nJr(s+1)+n\ensuremath{-}1. Thus the original cost of the output is at most

\begin{verbatim}
2^{O(m^{\ensuremath{\beta}p})} (r(s+1)+1),
\end{verbatim}

which satisfies (6) for large m by w\textgreater \ensuremath{\beta}p. Since b=o(s) and r=b, T/L=min(r,K/L)=\ensuremath{\Omega}(m\^{}u). Hence O((log n)\^{}\ensuremath{\gamma})H = O(m\^{}\{\ensuremath{\gamma}p\}) 3rL is at most rT/4 for large m by u\textgreater \ensuremath{\gamma}p. This proves completeness. Including all 2\^{}h
guesses, with a\textless p, the total deterministic time is at most 2\textsuperscript{\{O(m}\{p(1+\ensuremath{\tau})\})\}. The exponent p(1+\ensuremath{\tau}) is strictly less than one, contradicting gap hardness. This proves the theorem.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

The theorem is conditional on the Satisfiability Hypothesis and imports a near-linear gap reduction and a local image encoding. It covers deterministic algorithms on general undirected graphs. The boundary \ensuremath{\beta}+\ensuremath{\tau}=1 and the region between
\ensuremath{\beta}+2\ensuremath{\gamma}=1 and \ensuremath{\beta}+\ensuremath{\gamma}=1 for polynomial time remain open. A small finite enumeration tested examples during development. The asymptotic result uses the analytical argument.

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

The reduction was internally reviewed. The package verifier identifies the analytical proof for manual review.

\subsection{References}\label{references}

The finite enumeration accompanying this proof tests the walk and projection arguments on small instances. None of the asymptotic inequalities is inferred from the enumeration. This proof leaves open the region between \ensuremath{\beta}+2\ensuremath{\gamma}=1 and \ensuremath{\beta}+\ensuremath{\gamma}=1 for
polynomial time with growing stretch. The general-graph randomized upper bound {[}5, Theorem 1.1{]} achieves cost O(n\^{}\ensuremath{\varepsilon}/\ensuremath{\varepsilon}) with diameter stretch O(1/\ensuremath{\varepsilon}), outside the excluded region. At \ensuremath{\gamma}=0 the forbidden exponents agree with those in the
directed cost--time tradeoff of {[}3{]}. We do not assert the boundary case \ensuremath{\beta}+\ensuremath{\tau}=1.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Hershkowitz, Huang, Jain and Korimilli, \href{https://arxiv.org/abs/2611.17201v1}{A Little Length Slack Goes a Long Way in Planar Length-Constrained Network Design}. See also Hershkowitz and Huang,
  \href{https://arxiv.org/abs/2510.09002v3}{Planar Length-Constrained Minimum Spanning Trees}, Theorem 1.2.
\item
  MIT Hardness Group et al., \href{https://arxiv.org/abs/2611.02650v2}{ETH is Dead, Long Live SH}.
\item
  Hajiaghayi and Yun, \href{https://arxiv.org/abs/2612.22610v2}{Tight Approximation Bounds for Group Steiner Tree and Directed Steiner Tree}.
\item
  \href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/broadcast-completion-time-coding-gap-unbounded/paper.md}{Unbounded broadcast completion-time gap}. The construction here
  uses separate histories and the first mismatch principle. All properties needed from that idea are proved above.
\item
  Hershkowitz and Huang, \href{https://arxiv.org/abs/2410.08170v2}{Simple Length-Constrained Minimum Spanning Trees}.
\end{enumerate}

\end{document}